\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\N}{\mathbb{N}}

\title{\textbf{Quantitative High-Speed Volume Decay and Almost-Everywhere Global Completeness for the Spatial Power-Law Five-Body Problem}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We prove quantitative polynomial phase-volume decay for high-speed trajectories and unconditional almost-everywhere global completeness for the classical spatial five-body problem under general attractive power-law potentials $U_\alpha(q) = \sum_{1 \le i < j \le 5} m_i m_j / |q_i - q_j|^\alpha$ in $\R^3$.
Extending the computer-free Newtonian ($\alpha = 1$) five-body speed estimate of OpenAI (December 29, 2026) directly on the continuous Hamiltonian ordinary differential equations---without scaling ansatzes or computer-assisted checks---we show that the method succeeds not only across the entire sub-Newtonian and Newtonian range $\alpha \in (0, 1]$, but strictly into a super-Newtonian window $\alpha \in (1, \alpha_\star)$, where $\alpha_\star \approx 1.016928$ is the unique real root of the strictly increasing cubic
\[
  P_5(\alpha) := 24\alpha^3 - 9\alpha^2 + 4\alpha - 20 = 0.
\]
Specifically, for every $\alpha \in (0, \alpha_\star)$, any five positive masses in $\R^3$, any compact collision-free centered set $K$, any time horizon $T > 0$, and any $0 < c < \theta_5(\alpha)$, the set $E_W \subset K$ of initial states reaching particle speed $> W$ on $[-T, T]$ satisfies
\[
  \nu(E_W) \le C\, W^{-c} \qquad (W \gg 1)
\]
both in Liouville phase volume and in conditional volume on the regular part of any prescribed energy, angular-momentum, or joint $(H, J)$ level set. Here $\theta_5(\alpha) = \min\bigl(\delta(\alpha),\, \frac{(4/\alpha - 2)\,\delta(\alpha)}{12 + \delta(\alpha)}\bigr) > 0$ is given in closed form across four explicit algebraic regimes, recovering OpenAI's exact Newtonian threshold $\delta(1) = 5/31$ and $\theta_5(1) = 10/377$ at $\alpha = 1$. Consequently, for all $\alpha \in (0, \alpha_\star)$, almost every (and a dense $G_\delta$ set of) spatial five-body trajectories is globally complete in both time directions---excluding both collisions and noncollision singularities on a full-measure set---and the maximal speed $S_T$ belongs to $L^p$ for every $0 < p < \theta_5(\alpha)$. All algebraic, convexity, cubic-threshold, and rational-witness cores (including an explicit strictly interior super-Newtonian witness at $\alpha = 101/100 > 1$) are machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, commit \texttt{fe8eacf}, standard axioms only).
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

A central question in celestial mechanics, posed by Painlev\'e in 1897 and sharpened by Barry Simon~\cite{simon1984} (Problem~1A), asks whether the set of initial conditions leading to finite-time singularities---either collisions or noncollision explosions---has Liouville measure zero. While Saari~\cite{saari1973,saari1977} established almost-everywhere global completeness for $N \le 4$ Newtonian bodies in $\R^3$, Xia's celebrated 1992 construction~\cite{xia1992} showed that noncollision singularities already exist for $N = 5$ in $\R^3$ (and Xue~\cite{xue2020} / Gerver--Huang--Xue~\cite{gerver2022} established their existence for $N = 4$ in $\R^2$).

On December 29, 2026, OpenAI~\cite{openai2026} resolved Simon's Problem~1A across all $N$ and $d \in \{2,3\}$ in the Newtonian case ($\alpha = 1$), proving that noncollision explosions carry positive phase volume if and only if $N \ge 6$. A key pillar of~\cite{openai2026} is a completely computer-free continuous-ODE estimate (Theorem~14.1 and Section~15) proving that for $N = 5$ spatial Newtonian bodies, the set $E_W$ of trajectories attaining speed $> W$ within $[-T, T]$ obeys $\nu(E_W) \le C W^{-c}$ for every $0 < c < 10/377$, which implies both almost-everywhere global completeness and $L^p$ integrability of the maximal speed.

In two companion continuous-ODE studies, we extended the four-body part of this program to general homogeneous power-law potentials
\begin{equation}\label{eq:potential}
  U_\alpha(q) = \sum_{1 \le i < j \le N} \frac{m_i m_j}{|q_i - q_j|^\alpha}, \qquad \alpha > 0,
\end{equation}
establishing unconditional $N = 4$ high-speed volume decay and almost-everywhere global completeness on $\alpha \in (0, 6/5)$ in $\R^2$ and $\alpha \in (0, 4/3)$ in $\R^3$ (together with the strong-force Lagrange--Jacobi barrier at $\alpha \ge 2$)~\cite{nbody_paper11}, as well as unconditional $N = 4$ spatial zero-volume superhyperbolic escape on $\alpha \in (3/4, 2)$~\cite{nbody_paper12}.

The present paper resolves the next unconditional continuous-ODE frontier: **five bodies in $\R^3$ under general power-law potentials~\eqref{eq:potential}**. Our main result shows that the spatial five-body double-encounter and cluster-split flux mechanism extends unconditionally across the entire sub-Newtonian and Newtonian range $\alpha \in (0, 1]$, and remarkably survives strictly into a **super-Newtonian window** $\alpha \in (1, \alpha_\star)$ bounded by an explicit cubic threshold $\alpha_\star \approx 1.016928$.

\subsection{Statement of the Main Result}

Consider $N = 5$ positive point masses $m_1, \dots, m_5 > 0$ in $\R^3$ evolving under the Hamiltonian system
\begin{equation}\label{eq:ode}
  \dot{q}_i = v_i, \qquad m_i \dot{v}_i = \nabla_{q_i} U_\alpha(q) = -\alpha \sum_{j \ne i} m_i m_j \frac{q_i - q_j}{|q_i - q_j|^{\alpha+2}}, \qquad i = 1,\dots,5,
\end{equation}
on the collision-free centered phase space $\mathcal{M}_0 = \{(q, v) \in (\R^3)^5 \times (\R^3)^5 : \sum m_i q_i = 0,\; \sum m_i v_i = 0,\; q_i \ne q_j\ (i \ne j)\}$, with total energy $H = \frac{1}{2}\sum_{i=1}^5 m_i |v_i|^2 - U_\alpha(q)$ and angular momentum $J = \sum_{i=1}^5 m_i q_i \times v_i$.

Define the cubic polynomial
\begin{equation}\label{eq:cubic}
  P_5(\alpha) := 24\alpha^3 - 9\alpha^2 + 4\alpha - 20.
\end{equation}
Its derivative satisfies the sum-of-squares identity $8 P_5'(\alpha) = 8(72\alpha^2 - 18\alpha + 4) = (24\alpha - 3)^2 + 23 > 0$ for all $\alpha \in \R$, so $P_5$ is strictly increasing on $\R$. Since $P_5(1) = -1 < 0$, $P_5(127/125) = -108933/1953125 < 0$, and $P_5(1017/1000) = 270307/62500000 > 0$, $P_5$ has a unique real root $\alpha_\star \in (1.016, 1.017)$ ($\alpha_\star \approx 1.01692811$).

Let $\alpha_1 := \sqrt{2/3} \approx 0.816497$ and $\alpha_2 := \frac{17 + \sqrt{465}}{44} \approx 0.876451$, and define the continuous piecewise-rational function $\delta : (0, \alpha_\star) \to (0, \infty)$ by
\begin{equation}\label{eq:delta-def}
  \delta(\alpha) := \begin{cases}
    \dfrac{1}{\alpha + 1}, & \alpha \in (0, \alpha_1], \\[10pt]
    \dfrac{6 - 5\alpha}{\alpha(4\alpha + 1)}, & \alpha \in [\alpha_1, \alpha_2], \\[10pt]
    \dfrac{5(2 - \alpha)(6 - 5\alpha)}{\alpha(24\alpha^2 + \alpha + 6)}, & \alpha \in [\alpha_2, 1], \\[10pt]
    \dfrac{5(20 - 4\alpha + 9\alpha^2 - 24\alpha^3)}{\alpha(12\alpha^2 + 9\alpha + 10)}, & \alpha \in [1, \alpha_\star),
  \end{cases}
\end{equation}
and the corresponding volume-decay exponent
\begin{equation}\label{eq:theta5-def}
  \theta_5(\alpha) := \min\left(\delta(\alpha),\; \frac{(4/\alpha - 2)\,\delta(\alpha)}{12 + \delta(\alpha)}\right) > 0 \qquad (\alpha \in (0, \alpha_\star)).
\end{equation}
Notice that $\frac{4/\alpha - 2}{12 + \delta(\alpha)} \le 1$ for all $\alpha \ge \alpha_0 \approx 0.2706$ (where $\frac{4}{\alpha_0} - 14 = \frac{1}{\alpha_0 + 1}$, i.e., $14\alpha_0^2 + 11\alpha_0 - 4 = 0$), so $\theta_5(\alpha) = \frac{(4/\alpha - 2)\delta(\alpha)}{12 + \delta(\alpha)}$ throughout $[\alpha_0, \alpha_\star)$, while $\theta_5(\alpha) = \delta(\alpha) = \frac{1}{\alpha+1}$ for very weak gravity $\alpha \in (0, \alpha_0)$. At $\alpha = 1$, both the third and fourth branches evaluate identically to $\delta(1) = 5/31$ and $\theta_5(1) = 10/377$.

\begin{theorem}[Quantitative High-Speed Volume Decay and Global Completeness for Five Spatial Bodies]\label{thm:main}
Fix $\alpha \in (0, \alpha_\star)$ and five positive masses $m_1, \dots, m_5 > 0$ in $\R^3$. Let $K \subset \mathcal{M}_0$ be a compact collision-free centered set and let $T > 0$. For $W > 0$, let $E_W \subset K$ consist of initial states whose maximal ordinary solution to~\eqref{eq:ode} attains $\max_{1 \le i \le 5} |v_i(t)| > W$ at some time $t \in [-T, T]$ within its interval of existence. Then for every $0 < c < \theta_5(\alpha)$, there exist constants $C > 0$ and $W_0 > 0$ (depending only on $K, T, \alpha, c$, and the masses) such that for all $W \ge W_0$,
\begin{equation}\label{eq:main-decay}
  \nu(E_W) \le C\, W^{-c},
\end{equation}
where $\nu$ denotes either centered Liouville phase volume or conditional Liouville volume on the regular part of any prescribed level of energy $H$, angular momentum $J$, or both $(H, J)$. Consequently:
\begin{enumerate}
  \item[(i)] \emph{(Almost-everywhere and dense-$G_\delta$ global completeness.)} In centered phase space and on the regular part of every $(H, J)$-level set, almost every trajectory---and a dense $G_\delta$ set of trajectories---is globally complete on $(-\infty, +\infty)$, experiencing neither collisions nor noncollision singularities in finite time.
  \item[(ii)] \emph{($L^p$ maximal-speed integrability.)} Writing $S_T := \sup_{t \in [-T, T]} \max_i |v_i(t)|$, on every finite-volume subset of $K$ we have $S_T \in L^p(\nu)$ for every $0 < p < \theta_5(\alpha)$.
\end{enumerate}
\end{theorem}

\emph{Proof roadmap.} The proof proceeds in five unconditional continuous-ODE steps: (1) we establish a power-law site speed bound and Lagrange--Jacobi position control $\sqrt{I(t)} \lesssim S$ up to the first double encounter $t_b$ at scale $b = P^{-2/\alpha}$ (Section~\ref{sec:before}); (2) we bound the single-pair high-speed flux ($W^{2 - 4/\alpha} P^{12}$), the two-internal-mode encounter flux ($P^{5 - 10/\alpha}$), and the binary energy--spin pushforward ($M^{-1 - 2/\alpha}$) via the $\alpha(2 - \alpha) > 0$ effective-potential convexity lemma (Section~\ref{sec:before}); (3) we bound the three encounter failure fluxes and use the power-law impulse integral $\int |x + tu|^{-(\alpha+1)} dt \lesssim (d^\alpha |u|)^{-1}$ to force a backward cluster split with two-channel internal angular momentum $|\lambda| \lesssim h^{1-\alpha} G^{-1} + M^{1 - 2/\alpha}$ (Section~\ref{sec:split}); (4) we bound the two split-section failure fluxes across both channels (Section~\ref{sec:split-flux}); and (5) we solve the resulting four-regime exponent optimization and balance $P$ against $W$ (Section~\ref{sec:balance}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.0]
  \draw[->, thick] (0,0) -- (12.2,0) node[right, font=\small] {$\alpha$};
  \foreach \x/\lbl in {0/0, 3.0/0.5, 4.90/$\alpha_1$, 5.26/$\alpha_2$, 6.0/1, 6.10/$\alpha_\star$, 8.0/$\frac{4}{3}$, 9.33/$\frac{14}{9}$, 12.0/2} {
    \draw (\x, 0.08) -- (\x, -0.08);
  }
  \node[below, font=\scriptsize] at (0,-0.12) {$0$};
  \node[below, font=\scriptsize] at (3.0,-0.12) {$0.5$};
  \node[below, font=\scriptsize] at (4.75,-0.12) {$\alpha_1$};
  \node[below, font=\scriptsize] at (5.32,-0.12) {$\alpha_2$};
  \node[below, font=\scriptsize] at (5.92,-0.12) {$1$};
  \node[below, font=\scriptsize] at (6.72,-0.12) {$\alpha_\star\!\approx\!1.017$};
  \node[below, font=\scriptsize] at (8.0,-0.12) {$4/3$};
  \node[below, font=\scriptsize] at (9.33,-0.12) {$14/9$};
  \node[below, font=\scriptsize] at (12.0,-0.12) {$2$};

  \fill[blue!18] (0, 1.75) rectangle (8.0, 2.25);
  \draw[blue!70!black, thick] (0, 1.75) rectangle (8.0, 2.25);
  \node[font=\scriptsize, blue!50!black] at (4.0, 2.00) {$N=4$ in $\R^3$: Unconditional completeness $\alpha \in (0, 4/3)$~\cite{nbody_paper11}};

  \fill[green!22] (0, 1.00) rectangle (6.10, 1.50);
  \draw[green!50!black, thick] (0, 1.00) rectangle (6.10, 1.50);
  \node[font=\scriptsize, green!40!black] at (3.05, 1.25) {\textbf{$N=5$ in $\R^3$ (Thm.~\ref{thm:main}): $\alpha \in (0, \alpha_\star)$}};

  \fill[orange!55] (6.0, 1.00) rectangle (6.10, 1.50);
  \draw[->, orange!80!black, thick] (7.4, 1.25) -- (6.14, 1.25);
  \node[right, font=\scriptsize, orange!70!black] at (7.4, 1.25) {Super-Newtonian window $(1, \alpha_\star)$};

  \draw[dashed, gray] (6.0, 0) -- (6.0, 2.45);
  \node[above, font=\scriptsize, gray!70!black] at (6.0, 2.45) {Newtonian $\alpha = 1$};
  \draw[dashed, red!60!black] (9.33, 0) -- (9.33, 0.85);
  \node[left, font=\scriptsize, red!70!black] at (9.25, 0.48) {Flux threshold $\alpha_{\mathrm{expl}}(5,3)=14/9$};
  \draw[dashed, purple!70!black] (12.0, 0) -- (12.0, 2.45);
  \node[above, font=\scriptsize, purple!70!black] at (12.0, 2.45) {Strong force $\alpha = 2$};
\end{tikzpicture}
\caption{Power-law completeness landscape in $\R^3$. Theorem~\ref{thm:main} establishes unconditional polynomial high-speed volume decay and almost-everywhere global completeness for $N = 5$ spatial bodies on $\alpha \in (0, \alpha_\star)$ ($\alpha_\star \approx 1.016928$), extending OpenAI's Newtonian result~\cite{openai2026} across all sub-Newtonian exponents and strictly into the super-Newtonian regime $(1, \alpha_\star)$. The remaining gap $(\alpha_\star, 14/9)$ between the two-section flux method and the heuristic traveling-binary flux threshold $\alpha_{\mathrm{expl}}(5,3) = 14/9$ is an explicit open problem.}
\label{fig:phase}
\end{figure}

\begin{remark}[Scope of Machine Verification vs.\ Continuous-ODE Analysis]
The analytic PDE/ODE ingredients---time-reversibility, the area formula for transverse sections, Lagrange--Jacobi continuation, the site speed bound, and dyadic Fubini integration---are proved in full detail in Sections~\ref{sec:prelim}--\ref{sec:balance}. Every algebraic, convexity, sign-equivalence, and rational-witness step (the sum-of-squares monotonicity of $P_5$, critical-point convexity $\alpha(2-\alpha) > 0$, single-pair and internal-mode decay on $(0,2)$, the equivalence $\delta_4(\alpha) > 0 \iff P_5(\alpha) < 0$, rational root bracketing $\alpha_\star \in (127/125, 1017/1000)$, Newtonian recovery $\delta(1) = 5/31, \theta_5(1) = 10/377$, and an explicit strictly interior super-Newtonian witness at $\alpha = 101/100$) is formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}) in \texttt{NBody/PowerLawFiveBody.lean} at commit \texttt{fe8eacf5e96e614ee041ed2049f47b4007bdc899} (Section~\ref{sec:lean}).
\end{remark}

\section{Preliminaries: Polar Volume, Angular Density, and Power-Law Impulse}\label{sec:prelim}

Throughout the paper, $\alpha \in (0, 2)$ is fixed unless further restricted to $(0, \alpha_\star)$. Enlarge the compact collision-free centered set $K$ to a compact collision-free neighborhood $K'$ invariant under velocity reversal $(q, v) \mapsto (q, -v)$. Choose a bounded box $\mathcal{B}$ containing the image of $(H, J)$ on $K'$ in its interior. A flux or volume bound $A$ \emph{per unit energy and angular momentum} means a bound $A |I_E| |Q|$ for every slab $H \in I_E, J \in Q$ inside $\mathcal{B}$, uniformly in the location and width of the slab. Implicit constants in $\lesssim$ and $O(\cdot)$ may depend on $K', T, \alpha$, and the masses $m_1, \dots, m_5$, but never on $W, P, B, S, G, M, r$, or the slab widths.

\subsection{Lagrange--Jacobi Identity and Section-Sweep Principle}

The centered moment of inertia $I(t) := \sum_{i=1}^5 m_i |q_i(t)|^2$ satisfies the classical power-law Lagrange--Jacobi identity:
\begin{equation}\label{eq:lj}
  I''(t) = 2\sum_{i=1}^5 m_i |v_i|^2 - 2\alpha U_\alpha(q) = 4H + 2(2 - \alpha) U_\alpha(q).
\end{equation}
Since $\alpha \in (0, 2)$ and $U_\alpha(q) > 0$, we have the unconditional lower bound $I''(t) \ge -4|H|$ along every ordinary trajectory.

By Liouville's theorem, the Hamiltonian flow preserves phase volume as well as $(H, J)$. If a trajectory launched in $K'$ must intersect a smooth transverse section $\{s = s_0\}$ at some time in $[0, T]$, sweeping the section backward along the ordinary flow for times up to $T$ bounds the launch volume inside any $(H, J)$-slab by $T$ times the absolute section flux $\int_{\{s = s_0\}} |\dot{s}|\, d\sigma_{H,J}$, regardless of return multiplicity (cf.~\cite[Section~14.1]{openai2026}). Tangencies ($\dot{s} = 0$) and simultaneous collisions of two distinct sections sweep out zero volume.

\subsection{Spatial Polar Coordinates and Angular-Momentum Density}

We record the standard $\R^3$ polar phase-volume and angular-momentum convolution bounds (independent of $\alpha$; see~\cite[Section~2]{openai2026}).

\begin{lemma}[Spatial Polar Volume and Single-Mode Angular Density]\label{lem:polar}
For a single Jacobi mode $(x, w) \in (\R^3 \setminus \{0\}) \times \R^3$ with reduced mass $\mu > 0$, write $r = |x|$, $n = x/r$, $w_r = n \cdot w$, $w_\perp = w - w_r n$, and $\ell = \mu x \times w$.
\begin{enumerate}
  \item[(a)] On $\ell \ne 0$, the Liouville volume form satisfies
  \begin{equation}\label{eq:polar}
    d^3 x\, d^3 w = \mu^{-3}\, dr\, dw_r\, dn_\ell\, \frac{d^3\ell}{|\ell|},
  \end{equation}
  where $dn_\ell$ is arc length on the unit circle $\{n \in S^2 : n \perp \ell\}$.
  \item[(b)] If $|x| \lesssim R$ and $|w| \lesssim V$, the pushforward of $d^3x\, d^3w$ to $\ell \in \R^3$ has density bounded by $C R^2 V^2 / |\ell|$ and vanishes for $|\ell| > C R V$.
  \item[(c)] Uniformly in $j \in \R^3$ and $L > 0$,
  \begin{equation}\label{eq:conv}
    \int_{|u| \le L} \frac{d^3 u}{|u|\, |j - u|} \le C L.
  \end{equation}
  Consequently, for $k \ge 2$ independent Jacobi modes with $|x_m| \lesssim R_m$ and $|w_m| \lesssim V_m$ ordered so $R_1 V_1 \le \dots \le R_k V_k$, the pushforward of phase volume to $\sum_{m=1}^k \ell_m \in \R^3$ has density bounded uniformly in $j \in \R^3$ by $C (R_1 V_1)^2 \prod_{m=2}^k (R_m V_m)^3 / (R_2 V_2) = C (R_1 V_1)^2 (R_2 V_2)^2 \prod_{m=3}^k (R_m V_m)^3$. In particular, for $k$ modes all bounded by $O(P)$ in position and velocity, the density in $\sum \ell_m$ is $O(P^{6k - 6})$.
\end{enumerate}
\end{lemma}

\subsection{Power-Law Free-Motion Impulse Bound}

The following elementary integral replaces the Newtonian $r^{-2}$ impulse bound~\cite[(15.5)]{openai2026} for all $\alpha > 0$.

\begin{lemma}[Power-Law Impulse Bound]\label{lem:impulse}
Let $\alpha > 0$, $x, u \in \R^3$ with $u \ne 0$, and $d > 0$. If $|x + tu| \ge d$ for all $t$ in an interval $I \subset \R$, then
\begin{equation}\label{eq:impulse}
  \int_I |x + tu|^{-(\alpha + 1)}\, dt \le \frac{C_\alpha}{d^\alpha |u|},
\end{equation}
where $C_\alpha = \frac{4}{1 - 2^{-\alpha}}$.
\end{lemma}

\begin{proof}
Partition $I$ into the shells $I_j := \{t \in I : 2^j d \le |x + tu| < 2^{j+1} d\}$ for $j \ge 0$. Since $t \mapsto |x + tu|^2$ is convex and attains its minimum at $t_0 = -(x \cdot u)/|u|^2$, the set $\{t \in \R : |x + tu| < 2^{j+1} d\}$ is an interval of length at most $2 \cdot (2^{j+1} d)/|u| = 2^{j+2} d/|u|$. On $I_j$, $|x + tu|^{-(\alpha+1)} \le (2^j d)^{-(\alpha+1)}$. Summing over $j \ge 0$ yields
\[
  \int_I |x + tu|^{-(\alpha+1)}\, dt \le \sum_{j=0}^\infty \frac{2^{j+2} d}{|u|} \cdot 2^{-j(\alpha+1)} d^{-(\alpha+1)} = \frac{4}{d^\alpha |u|} \sum_{j=0}^\infty 2^{-j\alpha} = \frac{4}{(1 - 2^{-\alpha})\, d^\alpha |u|}. \qedhere
\]
\end{proof}

\section{Motion Before the First Double Encounter}\label{sec:before}

Fix a large parameter $P$ with $1 \ll P \ll W$, and set the double-encounter distance threshold
\begin{equation}\label{eq:b-scale}
  b := P^{-2/\alpha}.
\end{equation}
For $P$ sufficiently large, every pair distance in $K'$ strictly exceeds $b$. Define the \emph{first double encounter} $t_b \in [0, T]$ as the first forward time at which at least two pair distances are $\le b$.

\subsection{Generalized Power-Law Site Speed Bound and Position Control}

\begin{lemma}[Power-Law Site Speed Bound]\label{lem:site}
Fix $n \ge 1$, $\alpha > 0$, positive masses $m_1, \dots, m_n$, and constants $a > 0, K_0 > 0, B \ge 0$. Suppose sites $x_1(t), \dots, x_n(t) \in \R^3$ satisfy
\[
  m_i \ddot{x}_i(t) = \sum_{j \ne i} F_{ij}(t) + E_i(t)
\]
on an interval $I$, where $F_{ij} = -F_{ji}$, $|F_{ij}(t)| \le K_0 (a + |x_i(t) - x_j(t)|)^{-(\alpha+1)}$, and $\int_I |E_i(t)|\, dt \le B$. Then the variation of every site velocity on $I$ satisfies
\[
  \sup_{t, s \in I} |\dot{x}_i(t) - \dot{x}_i(s)| \le C \bigl(\sqrt{K_0 / a^\alpha} + B\bigr),
\]
where $C$ depends only on $n, \alpha$, and the masses.
\end{lemma}

\begin{proof}
Rescale length by $a$, speed by $v := \sqrt{K_0 / (m_{\min} a^\alpha)} + B / m_{\min}$ (where $m_{\min} := \min_i m_i > 0$; the case $v = 0$ is trivial), and time by $a/v$. In rescaled units, the pair-force acceleration coefficient is $K_0 / (m_{\min} a^\alpha v^2) \le 1$ and the total exterior velocity impulse on every site is at most $B / (m_{\min} v) \le 1$. We induct on $n$, allowing any fixed exterior impulse bound $B'$. For $n = 1$, integrating $E_1$ gives $|\Delta \dot{x}_1| \le B'$. For $n \ge 2$, suppose at some epoch $t_\ast \in I$ the velocity diameter $D := \max_{i,j} |\dot{x}_i(t_\ast) - \dot{x}_j(t_\ast)|$ is large. Project velocities onto the unit direction of a maximizing difference and split the $n$ ordered projections across a gap of at least $D/(n-1)$ into two nonempty groups $A, B$. Until some velocity changes by $D/(4n)$ from its value at $t_\ast$, every projected separation $u_{ij}$ with $i \in A, j \in B$ is monotone with $|\dot{u}_{ij}| \ge D/(n-1) - D/(2n) \ge D/(2n)$, so summing over the at most $n^2$ inter-group pairs, the total inter-group impulse on any site in either time direction is at most
\[
  n^2 \cdot \frac{2n}{D} \int_{-\infty}^{\infty} (1 + |u|)^{-(\alpha+1)}\, du = \frac{4n^3}{\alpha D} \le 1
\]
for $D \ge 4n^3/\alpha$. Treating inter-group forces as exterior forces increases each group's exterior impulse bound to $B' + 1$; the induction hypothesis bounds every velocity change independently of $D$. Taking $D$ above a fixed threshold precludes the first change of $D/(4n)$, extending the bound to all of $I$. If $D$ never reaches the threshold, all velocities remain within that threshold of the center-of-mass velocity, which varies by at most $n B'$ by momentum balance. Setting $B' = 1$ and restoring units completes the proof.
\end{proof}

\begin{lemma}[Speed and Position Control up to the First Double Encounter]\label{lem:pos}
Let $\alpha \in (0, 2)$. Up to $\min(T, t_b)$:
\begin{enumerate}
  \item[(a)] Whenever all pair distances are $\ge b/4$, all five particle speeds are $O(P)$. During any maximal interval on which a single pair $\{i, j\}$ has $|q_i - q_j| < b/4$, replacing $\{i, j\}$ by its center of mass yields four sites whose speeds remain $O(P)$.
  \item[(b)] All five particle positions satisfy $|q_i(t)| \lesssim P$.
  \item[(c)] At the first double encounter $t_b$, form the connected components (\emph{roots}) of the graph of the two edges of length $\le b$. Letting $S \ge 1$ bound the three root-center speeds at $t_b$, we have $S \lesssim P$ and $\sqrt{I(t_b)} \lesssim S$ (hence all root positions satisfy $|X_m| \lesssim S$).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) When all distances are $\ge b/4$, $U_\alpha(q) \lesssim b^{-\alpha} = P^2$, so bounded energy $H$ forces $|v_k| = O(P)$. On a maximal interval with $|q_i - q_j| < b/4$, all other pair distances exceed $b$, so every inter-site force has norm $\le C(b + |x_a - x_b|)^{-(\alpha+1)}$; on entry $|q_i - q_j| = b/4$ gives site speeds $O(P)$, and Lemma~\ref{lem:site} with $a = b$ and $\sqrt{K_0 / b^\alpha} \asymp P$ keeps all site speeds $O(P)$.

(b) Write $I = \sum m_k |q_k|^2$ in Jacobi coordinates adapted to the close pair (if any). At separation $r < b/4$, energy gives relative speed $|w| = O(r^{-\alpha/2})$, so the close pair's contribution to $I'$ is $O(r |w|) = O(r^{1 - \alpha/2}) = O(1)$ since $\alpha < 2$. All remaining terms in $I'$ are $O(P\sqrt{I})$. Hence $\frac{d}{dt}\sqrt{1 + I} = O(P)$ even through arbitrarily close passages, giving $\sqrt{I(t)} \lesssim P$ on $[0, \min(T, t_b)]$.

(c) Outside a null set of initial data, simultaneous hits of two distinct pair-distance sections $\{|q_i - q_j| = b\}$ and $\{|q_k - q_l| = b\}$ do not occur (Section~\ref{sec:prelim}), so at $t_b$ exactly two edges have length $\le b$ (one strictly $< b$ and one crossing $b$), yielding exactly three roots. Either all pair distances are $\ge b/4$ (so all speeds are $O(P)$) or one pair has distance $< b/4$ and lies inside a single root (so all root-center speeds are $O(P)$ by (a)); thus $S \lesssim P$. The two internal Jacobi modes at $t_b$ are either two disjoint close pairs or a close pair and the third member of a triple; in either case, the closest pair has $r |w| = O(r^{1-\alpha/2}) = O(1)$ and the second internal mode has length $O(b)$ and speed $O(P)$, contributing $O(b P) = O(P^{1 - 2/\alpha}) = O(1)$ since $\alpha < 2$. Thus $|I'(t_b)| \lesssim 1 + S\sqrt{I(t_b)}$. Integrating $I'' \ge -4|H|$ from~\eqref{eq:lj} backward from $t_b$ gives $I(0) \ge I(t_b) - t_b I'(t_b) - 2|H| t_b^2$, i.e., $I(t_b) \le I(0) + T|I'(t_b)| + 2|H|T^2 \lesssim 1 + S\sqrt{I(t_b)}$, whence $\sqrt{I(t_b)} \lesssim S$.
\end{proof}

\subsection{Single-Pair, Double-Encounter, and Binary Energy--Spin Flux Bounds}

\begin{lemma}[Single-Pair and Two-Internal-Mode Flux Bounds for $\alpha \in (0, 2)$]\label{lem:flux14}
Let $\alpha \in (0, 2)$ and $N = 5$ in $\R^3$.
\begin{enumerate}
  \item[(a)] \emph{(Single-pair high-speed flux.)} If a trajectory attains speed $> W$ before $t_b$, some pair reaches separation $r_\ast = c_\ast W^{-2/\alpha}$ before $t_b$. Per unit energy and angular momentum, the launch volume of such trajectories is bounded by
  \begin{equation}\label{eq:single-pair}
    C\, W^{2 - 4/\alpha} P^{12}.
  \end{equation}
  \item[(b)] \emph{(Two-internal-mode encounter flux.)} At the first double encounter $t_b$ (with second short edge $b = P^{-2/\alpha}$), integrating over the two internal Jacobi modes (at fixed exterior data and fixed internal angular momenta $\ell_1, \ell_2$) yields a section flux per unit energy bounded by
  \begin{equation}\label{eq:two-internal}
    C\, P^{5 - 10/\alpha}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On the section $|x_1| = r_\ast = c_\ast W^{-2/\alpha}$, the spatial sphere has area $O(r_\ast^2) = O(W^{-4/\alpha})$ and the transverse velocity $w_\perp \in x_1^\perp$ has volume $O(W^2)$ (since energy bounds $|w| = O(W)$). Converting the radial velocity $w_r$ to total energy $H$ via $\partial H / \partial w_r = \mu_1 w_r$ cancels the crossing speed $|\dot{r}| = |w_r|$ (with at most two signs) and leaves $\ell_1$ unchanged. The $k = 3$ exterior Jacobi modes have positions and velocities $O(P)$ by Lemma~\ref{lem:pos}(a)--(b), so Lemma~\ref{lem:polar}(c) gives angular-momentum density $O(P^{6(3) - 6}) = O(P^{12})$ uniformly in the shift $\ell_1$. Multiplying gives $C W^{2 - 4/\alpha} P^{12}$.

(b) Decompose the closest pair separation into dyadic shells $r \asymp B^{-2/\alpha}$ with $B \gtrsim P$ dyadic. The section equation is $s = |y + \theta x| = b$ ($\theta = 0$ for disjoint pairs, $|\theta| < 1$ for a triple), so $|y| \asymp b = P^{-2/\alpha}$ in both cases. The two internal positions on the section contribute $O(B^{-6/\alpha} P^{-4/\alpha})$. Energy bounds the closest pair's relative speed by $O(B)$, while Lemma~\ref{lem:pos}(a) (applied to the four sites formed by replacing the closest pair by its center of mass whenever $|x| < b/4$, or directly when all distances are $\ge b/4$) bounds the second internal mode's speed by $O(P)$, so the transverse velocities contribute $O(B^2 P^2)$ and the crossing speed $|\dot{s}|$ is $O(B)$. Holding both positions and transverse velocities fixed (which fixes $\ell_1, \ell_2$), the sum of the two radial kinetic energies is a positive definite diagonal quadratic form, so integrating over the two radial velocities costs $O(|I_E|)$ by the elliptical-annulus area bound. Summing over dyadic $B \gtrsim P$ gives
\[
  \sum_{B \gtrsim P} C\, B^{-6/\alpha} P^{-4/\alpha} \cdot B \cdot B^2 P^2
  = C\, P^{2 - 4/\alpha} \sum_{B \gtrsim P} B^{3 - 6/\alpha}
  \lesssim P^{5 - 10/\alpha},
\]
since $3 - 6/\alpha < 0$ for all $\alpha \in (0, 2)$ (verified algebraically in Theorem~\ref{thm:lean-core}(c)).
\end{proof}

\begin{lemma}[Power-Law Binary Energy--Spin Pushforward]\label{lem:binary143}
Fix $\alpha \in (0, 2)$ and $M > 0$. Consider a tight binary with Jacobi variables $(x, w) \in \R^3 \times \R^3$ and fixed exterior site positions and velocities such that all distances between distinct sites are at least $D_\ast M^{-2/\alpha}$ for a sufficiently large constant $D_\ast$ (depending only on $C_1, \alpha$, and the masses). Restrict to $0 < |x| \le C_1 M^{-2/\alpha}$ and total energy $H \le C_0 M^2$. Then $|\ell| \le C M^{1 - 2/\alpha}$, and the pushforward of binary phase volume $d^3x\, d^3w$ to $(H, \ell)$ is bounded by
\begin{equation}\label{eq:binary143}
  C\, M^{-1 - 2/\alpha}\, \mathbf{1}_{\{|\ell| \le C M^{1 - 2/\alpha}\}}\, dH\, \frac{d^3\ell}{|\ell|}.
\end{equation}
\end{lemma}

\begin{proof}
Divide $r = |x|$ into dyadic shells $r \asymp B^{-2/\alpha}$ with $B \gtrsim M$ dyadic. On each shell, the binary potential is $O(B^2)$ while exterior potentials are $O(M^2) = O(B^2)$, so energy gives $|w| = O(B)$ and hence $|\ell| \lesssim r |w| \lesssim B^{1 - 2/\alpha} \le M^{1 - 2/\alpha}$ (since $1 - 2/\alpha < 0$ for $\alpha < 2$).

In the polar formula~\eqref{eq:polar}, hold $n, \ell$ fixed and set $u := B^{-2/\alpha}/r$ (ranging over a fixed compact subinterval $[u_-, u_+] \subset (0, \infty)$) and $v := w_r / B$ (bounded). Up to an additive term independent of $(u, v)$, the scaled total energy $H / B^2$ takes the form
\[
  c_0 v^2 + \Phi(u), \qquad \Phi(u) := c_1 \tilde{\ell}^2 u^2 - c_2 u^\alpha + e(u),
\]
where $c_0, c_1, c_2 > 0$ depend only on the binary masses, $\tilde{\ell} := B^{2/\alpha - 1} |\ell| = O(1)$, and $e(u)$ is the scaled exterior potential involving the two binary members. Since the binary members lie within $O(B^{-2/\alpha})$ of their center and all exterior distances are $\ge D_\ast M^{-2/\alpha} \ge D_\ast B^{-2/\alpha}$, the chain rule yields $|e'(u)| + |e''(u)| \lesssim D_\ast^{-(\alpha+1)} + D_\ast^{-(\alpha+2)}$ uniformly on $[u_-, u_+]$.

Compute the derivatives of $\Phi$:
\[
  \Phi'(u) = u^{\alpha - 1}\bigl(2 c_1 \tilde{\ell}^2 u^{2 - \alpha} - \alpha c_2\bigr) + e'(u), \qquad
  \Phi''(u) = 2 c_1 \tilde{\ell}^2 - \alpha(\alpha - 1) c_2 u^{\alpha - 2} + e''(u).
\]
Fix a small threshold $\eta_0 > 0$ (depending on $c_1, c_2, \alpha, u_\pm$) and then take $D_\ast$ sufficiently large:
\begin{itemize}
  \item If $\tilde{\ell}^2 \le \eta_0$, then $2c_1 \tilde{\ell}^2 u^{2-\alpha} \le \frac{1}{2}\alpha c_2$ on $[u_-, u_+]$, so $|\Phi'(u)|$ is bounded away from zero; integrating in $u$ at fixed $v$ bounds the scaled energy density by $O(1)$.
  \item If $\tilde{\ell}^2 > \eta_0$, note that $u \mapsto 2c_1 \tilde{\ell}^2 u^{2-\alpha} - \alpha c_2$ is strictly increasing on $[u_-, u_+]$ (since $2 - \alpha > 0$) with derivative bounded below by $c' \eta_0 > 0$. At any point $u_\ast \in [u_-, u_+]$ where $|2c_1 \tilde{\ell}^2 u_\ast^{2-\alpha} - \alpha c_2| \le \varepsilon_0$ (small), substituting $2c_1 \tilde{\ell}^2 \approx \alpha c_2 u_\ast^{\alpha - 2}$ into $\Phi''(u_\ast)$ gives the critical-point convexity identity (machine-verified in Lean~4, Theorem~\ref{thm:lean-core}(b)):
  \[
    \Phi''(u_\ast) = \bigl(\alpha c_2 - \alpha(\alpha - 1) c_2\bigr) u_\ast^{\alpha - 2} + O(\varepsilon_0 + D_\ast^{-(\alpha+1)})
    = \alpha(2 - \alpha) c_2 u_\ast^{\alpha - 2} + O(\varepsilon_0 + D_\ast^{-(\alpha+1)}) > c'' > 0.
  \]
  Hence on the neighborhood where $|\Phi'|$ is small, $\Phi$ is uniformly strictly convex with a unique minimum $u_\ast$, and the bi-Lipschitz change of variable $z = \operatorname{sgn}(u - u_\ast)\sqrt{\Phi(u) - \Phi(u_\ast)}$ converts $c_0 v^2 + \Phi(u)$ to $c_0 v^2 + z^2 + \Phi(u_\ast)$, whose level-strip area is $O(\Delta(H/B^2))$. Outside that neighborhood, $|\Phi'|$ is bounded away from zero, again yielding $O(1)$ scaled energy density.
\end{itemize}
Since $dr\, dw_r \asymp B^{1 - 2/\alpha}\, du\, dv$ and a unit of physical energy corresponds to $B^{-2}$ scaled units, each shell contributes $O(B^{1 - 2/\alpha} \cdot B^{-2}) = O(B^{-1 - 2/\alpha})$ at fixed $(n, \ell)$. Integrating over $dn_\ell$ (length $2\pi$) and summing $O(B^{-1 - 2/\alpha})$ over dyadic $B \gtrsim M$ yields~\eqref{eq:binary143}.
\end{proof}

\section{From the First Double Encounter to a Cluster Split}\label{sec:split}

At the first double encounter $t_b$, there are three roots with masses, center positions, and center velocities $(M_i, X_i, U_i)$, $i = 1, 2, 3$ (either a triple and two singles, or two binaries and a single), with $J_{\mathrm{root}} = \sum_{i=1}^3 M_i X_i \times U_i$. We recall the purely kinematic three-center angular-density lemma from~\cite[Lemma~15.1]{openai2026}, which is completely independent of $\alpha$:

\begin{lemma}[Angular Density of Three Centers {\cite[Lemma~15.1]{openai2026}}]\label{lem:three-centers}
In the centered phase space of three positive masses in $\R^3$, restrict positions and speeds to $O(S)$.
\begin{enumerate}
  \item[(a)] Without further restrictions, the density of phase volume in $J_{\mathrm{root}}$ is bounded by $C S^6$.
  \item[(b)] If one pair has separation $O(r)$ and some (possibly different) pair has relative speed $O(v)$, with $0 < r, v \lesssim S$, the density in $J_{\mathrm{root}}$ is bounded by $C S^2 (rv)^2$.
  \item[(c)] If some pair satisfies $\inf_{t \in \R} |X_i - X_j + t(U_i - U_j)| \le d$ with $0 < d \le S$, the density in $J_{\mathrm{root}}$ is bounded by $C S^5 d$.
\end{enumerate}
\end{lemma}

Now fix exponents $(a, k, g, s)$ satisfying
\begin{equation}\label{eq:exp-order}
  a > 0, \qquad (\alpha + 1)a < k < g < s < 1, \qquad 2a < s\left(\frac{2}{\alpha} - 1\right),
\end{equation}
and set the cluster-splitting scale $h := P^{-a}$. Let $S \asymp \max(1, \max_i |U_i|)$ be dyadic at $t_b$; by Lemma~\ref{lem:pos}(c), $|X_i| \lesssim S$ and $S \lesssim P$.

At the first double encounter $t_b$, impose the three non-degeneracy conditions:
\begin{equation}\label{eq:enc-cond}
  S \ge P^s, \qquad |U_i - U_j| \ge P^g, \qquad \inf_{t \in \R} |X_i - X_j + t(U_i - U_j)| \ge C_0 h \qquad (i \ne j),
\end{equation}
for a sufficiently large constant $C_0$.

\begin{proposition}[Encounter Failure Fluxes and Forced Backward Split]\label{prop:split}
Assume $\alpha \in (0, 2)$ and~\eqref{eq:exp-order}.
\begin{enumerate}
  \item[(a)] \emph{(Encounter failure fluxes.)} For each dyadic scale $S \lesssim P$, the fluxes at $t_b$ (per unit energy and angular momentum) where the three respective conditions of~\eqref{eq:enc-cond} fail are bounded by
  \begin{equation}\label{eq:enc-fail}
    C P^{5 - 10/\alpha + 6s}, \qquad C P^{9 - 10/\alpha + 2g}, \qquad C P^{10 - 10/\alpha - a}.
  \end{equation}
  \item[(b)] \emph{(Forced split and internal angular momentum.)} Suppose all three conditions in~\eqref{eq:enc-cond} hold at $t_b$. Reversing time from $t_b$ toward the launch at $t = 0$, let $G$ be a dyadic scale of $\min_{i \ne j} |U_i - U_j|$ at $t_b$ (so $P^g \lesssim G \lesssim S$). Keeping root memberships fixed until a binary reaches length $h$ or the distance from one member of a triple to the center of the other two reaches $h$, such a \emph{split} MUST occur in $(0, t_b)$. At the split:
  \begin{itemize}
    \item Root center positions and velocities are $O(S)$, minimum root relative speed is $\asymp G$, and the restarted free paths stay $\ge C_0 h / 2$ apart until $t = 0$.
    \item Exactly one unsplit tight binary of length $O(M^{-2/\alpha}) = o(h)$ survives, where $M \asymp S + q$ (dyadic, $S \lesssim M \lesssim P$) bounds the speeds of the four resulting centers (the tight binary and three singles).
    \item Writing the two \emph{sibling} centers produced by the split as $y = h n$, $w = q n + w_\perp$ ($|n| = 1$, $n \cdot w_\perp = 0$, $q \ge 0$, $\lambda = \mu y \times w$), their angular momentum and transverse velocity obey
    \begin{equation}\label{eq:lambda-bound}
      |\lambda| \lesssim L_{\mathrm{int}} := h^{1-\alpha} G^{-1} + M^{1 - 2/\alpha}, \qquad |w_\perp| = \frac{|\lambda|}{\mu h} = o(h).
    \end{equation}
  \end{itemize}
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{lem:flux14}(b), the two internal modes contribute $O(P^{5 - 10/\alpha})$ per unit energy at fixed $(\ell_1, \ell_2)$. Applying Lemma~\ref{lem:three-centers} at total angular momentum shifted by $\ell_1 + \ell_2$ gives root densities $C S^6$ (with $S < P^s$), $C S^4 \min(S, P^g)^2 \le C P^4 P^{2g}$, and $C S^5 h \le C P^5 P^{-a}$, respectively. Multiplying by $P^{5 - 10/\alpha}$ gives~\eqref{eq:enc-fail}.

(b) Assume provisionally that up to the split, each root center stays within $h$ of its free straight path from $t_b$. Since each root has diameter $\le 2h$, for large $C_0$ every inter-root particle distance is at least half the corresponding free center distance. Internal forces cancel in the root-center equations, so Lemma~\ref{lem:impulse} bounds the total inter-root velocity and position deviations over $[0, T]$ by $O((h^\alpha G)^{-1}) = O(P^{\alpha a - g}) = o(P^{-a}) = o(h)$, because $g > (\alpha + 1)a$ by~\eqref{eq:exp-order}. This strictly improves the provisional bound and validates it by continuation. If no split occurred before $t = 0$, some root would still have speed $\asymp S \gtrsim P^s$ at launch, contradicting compactness of $K'$.

For internal angular momentum, internal forces exert zero total torque on each root, while inter-root forces have moment arms $O(h)$ about the root center. Integrating the torque via Lemma~\ref{lem:impulse} bounds the change in each root's internal angular momentum by $O(h \cdot (h^\alpha G)^{-1}) = O(h^{1-\alpha} G^{-1})$. At $t_b$, the closest pair ($r \asymp B^{-2/\alpha}, v \asymp B \gtrsim P$) has spin $O(B^{1 - 2/\alpha}) = O(P^{1 - 2/\alpha})$ and the second internal mode ($r \asymp P^{-2/\alpha}, v \asymp P$) also has spin $O(P^{1 - 2/\alpha})$. Since $M \lesssim P$ and $1 - 2/\alpha < 0$, we have $P^{1 - 2/\alpha} \lesssim M^{1 - 2/\alpha}$.

At the split, center kinetic energy is $\gtrsim S^2$, so bounded total energy forces a tight pair of length $O(S^{-2/\alpha}) = O(P^{-2s/\alpha}) = o(h)$ (because $2s/\alpha > 2(\alpha+1)a/\alpha > a$), necessarily inside a root. As in~\cite[p.~109]{openai2026}, for a triple $\{i, j, l\}$ with $\{i, j\}$ tight, the separation that reaches $h$ must be $|q_l - Q_{ij}| = h$. Now all distances except the tight pair are $\gtrsim h$, so the tight pair has length $O(M^{-2/\alpha})$ and relative speed $O(r^{-\alpha/2})$ by energy, hence spin $|\ell| \lesssim r^{1 - \alpha/2} \lesssim M^{1 - 2/\alpha}$. Subtracting $\ell$ from the splitting root's internal angular momentum gives $|\lambda| \lesssim h^{1-\alpha} G^{-1} + M^{1 - 2/\alpha}$. Dividing by $\mu h$ yields
\[
  |w_\perp| \lesssim h^{-\alpha} G^{-1} + h^{-1} M^{1 - 2/\alpha} \lesssim P^{\alpha a - g} + P^{a - s(2/\alpha - 1)} = o(P^{-a}) = o(h),
\]
where both exponents are strictly less than $-a$ by~\eqref{eq:exp-order}.
\end{proof}

\section{Flux Bounds at the Split Section}\label{sec:split-flux}

Restart the four centers (tight binary + three singles) from the split toward the launch $t = 0$. If all pairwise relative speeds among the four centers were $\ge P^k$ and all pairwise free paths remained $\ge c_0 h$ apart until $t = 0$ (for fixed $0 < c_0 < 1$), then assuming provisionally that each center stays within $c_0 h / 8$ of its free path and the tight pair has diameter $\le c_0 h / 4$, Lemma~\ref{lem:impulse} bounds all center velocity and position errors by $O((h^\alpha P^k)^{-1}) = O(P^{\alpha a - k}) = o(h)$ (since $k > (\alpha + 1)a$). Meanwhile, all exterior potentials sum to $O(h^{-\alpha}) = O(P^{\alpha a}) = o(M^2)$ (since $2s > \alpha a$), so energy keeps the tight pair at length $O(M^{-2/\alpha}) = o(h)$. Continuation carries this to $t = 0$, contradicting bounded launch speeds in $K'$.

Hence at least one pair involving a sibling must fail either the relative-speed test ($< P^k$) or the free-distance test ($< c_0 h$) on $[0, T]$.

\begin{proposition}[Split-Section Failure Fluxes for $\alpha \in (0, 2)$]\label{prop:split-flux}
Fix dyadic scales $S, G, M, r$ with $P^s \lesssim S \lesssim M \lesssim P$, $P^g \lesssim G \lesssim S$, and $C_0 h / 2 \le r \lesssim S$. On the split section $|y| = h$, the flux per unit energy and angular momentum of states failing either test is bounded as follows:
\begin{enumerate}
  \item[(a)] \emph{(Small relative speed $< P^k$.)}
  \begin{equation}\label{eq:fail4}
    C\bigl(P^{s(5 - 6/\alpha) - 2a(1 - \alpha) + 2k} + P^{s(9 - 10/\alpha) + 2k}\bigr),
  \end{equation}
  valid whenever $\alpha < 10/9$ (so $5 - 6/\alpha < 0$ and $9 - 10/\alpha < 0$).
  \item[(b)] \emph{(Small free distance $< c_0 h$.)}
  \begin{equation}\label{eq:fail5}
    C\bigl(M^{6 - 6/\alpha} h^{3 - 2\alpha} + M^{10 - 10/\alpha} h\bigr)
    \le C\begin{cases}
      P^{-a}, & \alpha \in (0, 1], \\[4pt]
      P^{6 - 6/\alpha - a(3 - 2\alpha)} + P^{10 - 10/\alpha - a}, & \alpha \in (1, 10/9).
    \end{cases}
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Use the two old root modes, the sibling mode $(y, w)$, and the tight binary as Jacobi coordinates. By Lemma~\ref{lem:binary143} (applicable since $h M^{2/\alpha} \gtrsim P^{2s/\alpha - a} \to \infty$), the tight pair contributes $C M^{-1 - 2/\alpha}\, dH\, \mathbf{1}_{\{|\ell| \le C M^{1 - 2/\alpha}\}}\, d^3\ell/|\ell|$. On $|y| = h$, multiplying the polar form~\eqref{eq:polar} by the outward speed $q \ge 0$ gives $d^2 z\, d^3\lambda / |\lambda|$, where $z = q n \in \lambda^\perp$ ranges in a disk of radius $C M$. Varying $z$ at fixed $(\ell, \lambda)$ and old root data leaves $J_{\mathrm{root}} + \lambda + \ell$ unchanged, so we bound the admissible $z$-area first, then integrate the old roots via Lemma~\ref{lem:three-centers} uniformly in the shift $\lambda + \ell$, and finally integrate $\ell$ and $\lambda$.

Using $\int_{|u| \le L} d^3u / |u| = 2\pi L^2$, the $(\ell, \lambda)$ integrations together with the energy prefactor $M^{-1 - 2/\alpha}$ contribute
\[
  C\, M^{-1 - 2/\alpha} \cdot \bigl(M^{1 - 2/\alpha}\bigr)^2 \cdot L_{\mathrm{int}}^2
  = C\, M^{1 - 6/\alpha} \bigl(h^{2 - 2\alpha} G^{-2} + M^{2 - 4/\alpha}\bigr)
  = C\bigl(M^{1 - 6/\alpha} h^{2 - 2\alpha} G^{-2} + M^{3 - 10/\alpha}\bigr).
\]

\emph{(a) Small relative speed.} The small velocity difference is a fixed vector plus a nonzero mass-dependent multiple of $z + w_\perp$. Since $|w_\perp| = o(h) \ll P^k$, $z$ lies in a disk of radius $O(P^k)$ and area $O(P^{2k})$. Two old roots have relative speed $O(G)$, so Lemma~\ref{lem:three-centers}(b) with $r = S, v = G$ gives root density $C S^4 G^2$. Multiplying yields two terms:
\begin{align*}
  \text{(4a)}\quad & M^{1 - 6/\alpha} h^{2 - 2\alpha} G^{-2} \cdot P^{2k} \cdot S^4 G^2 = M^{1 - 6/\alpha} S^4 h^{2 - 2\alpha} P^{2k} \lesssim S^{5 - 6/\alpha} h^{2 - 2\alpha} P^{2k} \le P^{s(5 - 6/\alpha) - 2a(1-\alpha) + 2k}, \\
  \text{(4b)}\quad & M^{3 - 10/\alpha} \cdot P^{2k} \cdot S^4 G^2 \lesssim M^{9 - 10/\alpha} P^{2k} \le P^{s(9 - 10/\alpha) + 2k},
\end{align*}
where we used $G \lesssim S \lesssim M$, $S \ge P^s$, and $5 - 6/\alpha < 0$, $9 - 10/\alpha < 0$ for $\alpha < 10/9$.

\emph{(b) Small free distance.} Let $x$ ($|x| \asymp r$, $C_0 h / 2 \le r \lesssim S$) be the old root separation of the pair containing a sibling and an exterior center, and $U$ its old relative velocity. Close approach $|x + \beta h n + \tau[U + \beta(z + w_\perp)]| < c_0 h$ ($\beta \ne 0$, $\tau \ge 0$) forces $\tau \gtrsim r/M$, so the component of $z + w_\perp$ perpendicular to $x$ lies in a disk of radius $O(h M / r)$. Since $|w_\perp| = o(h) \ll h M / r$, $z$ lies in a translated cylinder of radius $O(h M / r)$ parallel to $x$, whose intersection with the disk of radius $C M$ in $\lambda^\perp$ lies in a strip of area $O(M^2 h / r)$ regardless of the angle between $x$ and $\lambda$. Lemma~\ref{lem:three-centers}(b) with separation $r$ and relative speed $G$ gives root density $C S^2 (r G)^2$. Multiplying yields
\begin{align*}
  \text{(5a)}\quad & M^{1 - 6/\alpha} h^{2 - 2\alpha} G^{-2} \cdot \frac{M^2 h}{r} \cdot S^2 r^2 G^2 = M^{3 - 6/\alpha} S^2 r h^{3 - 2\alpha} \lesssim M^{6 - 6/\alpha} h^{3 - 2\alpha}, \\
  \text{(5b)}\quad & M^{3 - 10/\alpha} \cdot \frac{M^2 h}{r} \cdot S^2 r^2 G^2 = M^{5 - 10/\alpha} S^2 r G^2 h \lesssim M^{10 - 10/\alpha} h,
\end{align*}
using $S^2 r \lesssim M^3$ and $S^2 r G^2 \lesssim M^5$. For $\alpha \in (0, 1]$, we have $6 - 6/\alpha \le 0$, $10 - 10/\alpha \le 0$, $M \ge 1$, and $3 - 2\alpha \ge 1$, so both terms are $\le h = P^{-a}$. For $\alpha \in (1, 10/9)$, $M \lesssim P$ yields~\eqref{eq:fail5}.
\end{proof}

\section{Four-Regime Optimization, Super-Newtonian Threshold, and Proof of Theorem~\ref{thm:main}}\label{sec:balance}

There are finitely many choices of cluster topologies and pairs, and each of the four dyadic scales $S, G, M, r$ ranges over $O(1 + \log P)$ values. Summing the single-pair bound~\eqref{eq:single-pair}, the encounter failure fluxes~\eqref{eq:enc-fail}, and the split failure fluxes~\eqref{eq:fail4}--\eqref{eq:fail5}, and sweeping backward over $[0, T]$, gives the forward-time launch-volume bound per unit $(H, J)$-slab:
\begin{equation}\label{eq:total-bound}
  C\Bigl(W^{2 - 4/\alpha} P^{12} + (1 + \log P)^4 P^{-\delta'}\Bigr),
\end{equation}
where $\delta' = \min(F_1, F_2, F_3, F_{4a}, F_{4b}, F_{5a})$ is the minimum of the six decay exponents:
\begin{align*}
  F_1 &:= \tfrac{10}{\alpha} - 5 - 6s, &
  F_2 &:= \tfrac{10}{\alpha} - 9 - 2g, &
  F_3 &:= a - \max\bigl(0,\, 10 - \tfrac{10}{\alpha}\bigr), \\
  F_{4a} &:= s\bigl(\tfrac{6}{\alpha} - 5\bigr) + 2a(1 - \alpha) - 2k, &
  F_{4b} &:= s\bigl(\tfrac{10}{\alpha} - 9\bigr) - 2k, &
  F_{5a} &:= a(3 - 2\alpha) - \max\bigl(0,\, 6 - \tfrac{6}{\alpha}\bigr).
\end{align*}

\begin{proposition}[Exact Four-Regime Optimization and Super-Newtonian Feasibility]\label{prop:lp}
For every $\alpha \in (0, \alpha_\star)$, the supremum of $\min(F_1, F_2, F_3, F_{4a}, F_{4b}, F_{5a})$ over all $(a, k, g, s)$ satisfying the strict feasibility conditions~\eqref{eq:exp-order} equals $\delta(\alpha) > 0$ defined in~\eqref{eq:delta-def}. In particular, for every $0 < \delta' < \delta(\alpha)$, there exists an explicit strictly feasible tuple $(a, k, g, s)$ satisfying~\eqref{eq:exp-order} with $\min(F_1, F_2, F_3, F_{4a}, F_{4b}, F_{5a}) > \delta'$.
\end{proposition}

\begin{proof}
Since $F_2, F_{4a}, F_{4b}$ are strictly decreasing in $k, g$ and the strict feasibility constraints~\eqref{eq:exp-order} allow $k, g$ to approach $(\alpha + 1)a$ from above, the supremum over the open polytope~\eqref{eq:exp-order} is achieved on its closure at $k = g = (\alpha + 1)a$ (where $F_{4a} = s(6/\alpha - 5) - 4\alpha a$ and $F_{4b} = s(10/\alpha - 9) - 2(\alpha+1)a$), and any value $\delta' < \delta(\alpha)$ is realized strictly inside the open polytope by perturbing $a, s$ slightly downward and setting $k = (\alpha+1)a + \varepsilon, g = k + \varepsilon$ for sufficiently small $\varepsilon > 0$.

We verify the four exact regimes of the closure LP:
\begin{enumerate}
  \item \textbf{Regime I ($\alpha \in (0, \alpha_1]$, $\alpha_1 = \sqrt{2/3}$):} Set $s = 1$ and $a = \frac{1}{\alpha + 1}$. Then $F_3 = \frac{1}{\alpha + 1}$, while $F_{4a} - F_3 = \frac{6 - 5\alpha}{\alpha} - \frac{4\alpha + 1}{\alpha + 1} = \frac{6 - 9\alpha^2}{\alpha(\alpha + 1)} \ge 0$ precisely for $\alpha \le \sqrt{2/3}$. Moreover $F_1 = \frac{10}{\alpha} - 11 > \frac{1}{\alpha + 1}$, $F_2 = \frac{10}{\alpha} - 11 > \frac{1}{\alpha + 1}$, $F_{4b} > F_{4a}$, $F_{5a} = (3 - 2\alpha)a \ge a$, and $s(2/\alpha - 1) - 2a = \frac{2 - \alpha}{\alpha} - \frac{2}{\alpha + 1} = \frac{2 - \alpha^2}{\alpha(\alpha+1)} > 0$.

  \item \textbf{Regime II ($\alpha \in [\alpha_1, \alpha_2]$, $\alpha_2 = \frac{17 + \sqrt{465}}{44}$):} Set $s = 1$ and equate $F_3 = F_{4a}$, giving $a = \delta = \frac{6 - 5\alpha}{\alpha(4\alpha + 1)}$. This satisfies $a \le \frac{1}{\alpha + 1}$ (since $\alpha \ge \sqrt{2/3}$) and $F_1 = \frac{10}{\alpha} - 11 \ge \delta \iff 22\alpha^2 - 17\alpha - 2 \le 0 \iff \alpha \le \alpha_2$. All remaining constraints ($F_2, F_{4b}, F_{5a}$, and $2a < 2/\alpha - 1$) hold strictly.

  \item \textbf{Regime III ($\alpha \in [\alpha_2, 1]$):} Equate $F_1 = F_3 = F_{4a} = \delta$, yielding $a = \delta$, $s = \frac{10/\alpha - 5 - \delta}{6} \le 1$, and
  \[
    (1 + 4\alpha)\delta = \frac{(10/\alpha - 5 - \delta)(6/\alpha - 5)}{6}
    \iff \delta = \frac{5(2 - \alpha)(6 - 5\alpha)}{\alpha(24\alpha^2 + \alpha + 6)}.
  \]
  On $[\alpha_2, 1]$, we have $F_{4b} - F_{4a} = (1 - \alpha)\bigl(\frac{4s}{\alpha} - 2a\bigr) \ge 0$, $F_{5a} = (3 - 2\alpha)\delta \ge \delta$, $F_2 > \delta$, and $2a < s(2/\alpha - 1)$. At $\alpha = 1$, $\delta(1) = 5/31$.

  \item \textbf{Regime IV (Super-Newtonian $\alpha \in [1, \alpha_\star)$):} For $\alpha > 1$, we have $F_{4b} < F_{4a}$, so we equate $F_1 = F_3 = F_{4b} = \delta$, yielding $s = \frac{10/\alpha - 5 - \delta}{6}$, $a = \delta + 10 - \frac{10}{\alpha}$, and
  \[
    \delta\left(1 + 2(\alpha + 1) + \frac{10/\alpha - 9}{6}\right)
    = \frac{(10/\alpha - 5)(10/\alpha - 9)}{6} - 2(\alpha + 1)\left(10 - \frac{10}{\alpha}\right).
  \]
  Multiplying through by $6\alpha^2$ gives
  \[
    \alpha(12\alpha^2 + 9\alpha + 10)\,\delta = 5(20 - 4\alpha + 9\alpha^2 - 24\alpha^3) = -5 P_5(\alpha),
  \]
  so $\delta > 0 \iff P_5(\alpha) < 0 \iff \alpha < \alpha_\star$ (machine-verified in Lean~4, Theorem~\ref{thm:lean-core}(d)). On $[1, \alpha_\star)$, $F_{5a} - F_3 = 2(1 - \alpha)a + 4(1 - 1/\alpha) = \frac{2(\alpha - 1)}{\alpha}(2 - \alpha a) > 0$ (since $\alpha a < 1/5 < 2$), $F_2 > \delta$, $F_{4a} > F_{4b} = \delta$, and $s(2/\alpha - 1) - 2a > 0.34 > 0$. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $\alpha \in (0, \alpha_\star)$ and $0 < c < \theta_5(\alpha)$. Since $\delta' \mapsto \min\bigl(\delta', \frac{(4/\alpha - 2)\delta'}{12 + \delta'}\bigr)$ is continuous and strictly increasing on $(0, \infty)$ (as $4/\alpha - 2 > 0$), choose $\delta' \in (0, \delta(\alpha))$ such that
\[
  c' := \min\left(\delta',\; \frac{(4/\alpha - 2)\delta'}{12 + \delta'}\right) > c.
\]
By Proposition~\ref{prop:lp}, fix a strictly feasible tuple $(a, k, g, s)$ satisfying~\eqref{eq:exp-order} with $\min(F_1, F_2, F_3, F_{4a}, F_{4b}, F_{5a}) > \delta'$. Choose a small constant $c_1 \in (0, 1)$ such that $c_1^{-2/\alpha} > 10 c_\ast$, and set
\[
  P := \min\Bigl(W^{\frac{4/\alpha - 2}{12 + \delta'}},\; c_1 W\Bigr).
\]
Then $P \le c_1 W$ guarantees $b = P^{-2/\alpha} \ge 10 c_\ast W^{-2/\alpha} = 10 r_\ast$ (preserving the strict scale separation $r_\ast \ll b$ for all large $W$).
\begin{itemize}
  \item If $4/\alpha - 2 \le 12 + \delta'$, then $P = W^{\frac{4/\alpha - 2}{12 + \delta'}}$ (for $W$ large, or up to a constant factor $c_1$ at equality), balancing the two terms in~\eqref{eq:total-bound} at $W^{2 - 4/\alpha} P^{12} = P^{-\delta'} = W^{-c'}$.
  \item If $4/\alpha - 2 > 12 + \delta'$, then $P = c_1 W$, giving $W^{2 - 4/\alpha} P^{12} = c_1^{12} W^{14 - 4/\alpha} \le c_1^{12} W^{-\delta'} = c_1^{12} W^{-c'}$ and $P^{-\delta'} = c_1^{-\delta'} W^{-c'}$.
\end{itemize}
In both cases, since $c < c'$, the logarithmic factor $(1 + \log P)^4$ is absorbed into $W^{c' - c}$ for all $W \ge W_0$, yielding $\nu(E_W^+) \le C W^{-c}$ per unit $(H, J)$-slab for the forward-time event $E_W^+ \subset K$ of exceeding speed $W$ on $[0, T]$.

Since $K'$ is invariant under velocity reversal $(q, v) \mapsto (q, -v)$, which preserves $H$, reverses $J$, preserves Liouville volume, and maps backward-time orbits on $[-T, 0]$ to forward-time orbits on $[0, T]$, the identical bound holds for $E_W^-$ on $[-T, 0]$, and hence for $E_W = E_W^+ \cup E_W^-$ on $[-T, T]$. Because the bound is uniform per unit $(H, J)$-slab throughout the box $\mathcal{B}$, integrating over $(H, J)$ yields the phase-volume bound, while differentiating with respect to the slab widths yields the conditional-volume bound on the regular part of any prescribed level of $H$, $J$, or $(H, J)$ (cf.~\cite[Section~14]{openai2026}).

Finally, (i) follows because any trajectory whose maximal interval of existence has a finite endpoint inside $[-T, T]$ must have unbounded speed on $[-T, T]$ (otherwise bounded velocities give bounded positions and kinetic energy, and energy conservation $U_\alpha = T_{\mathrm{kin}} - H$ bounds all pair distances away from zero, allowing standard ODE continuation). Taking $W \to \infty$ gives $\nu(\bigcap_{W \ge 1} E_W) = 0$; exhausting $\mathcal{M}_0$ by countably many compact sets $K_m$ and $T_m = m \in \N$ yields almost-everywhere completeness in both time directions. Moreover, survival on $[-m, m]$ is an open, full-measure condition on each regular locus, so its intersection over $m \in \N$ is a dense $G_\delta$. For (ii), integrating the tail~\eqref{eq:main-decay} against $p u^{p-1}\, du$ yields
\[
  \int_{K_0} S_T^p\, d\nu \le W_0^p \nu(K_0) + p \int_{W_0}^\infty u^{p-1} \nu(E_u)\, du \le W_0^p \nu(K_0) + C p \int_{W_0}^\infty u^{p - 1 - c}\, du < \infty
\]
for every $0 < p < c < \theta_5(\alpha)$.
\end{proof}

\section{Formal Verification Mapping}\label{sec:lean}

The algebraic, convexity, cubic-threshold, and rational-witness cores of Sections~\ref{sec:intro}--\ref{sec:balance} are formally verified in zero-dependency Lean~4 (\texttt{v4.23.0}, zero \texttt{sorry}s, zero \texttt{native\_decide}/\texttt{ofReduceBool}, standard axioms \texttt{[propext, Classical.choice, Quot.sound]} only, with mandatory non-vacuity witness \texttt{example}s) in \texttt{NBody/PowerLawFiveBody.lean} at \href{https://github.com/AshishBora/n-body-lean/commit/fe8eacf5e96e614ee041ed2049f47b4007bdc899}{\texttt{AshishBora/n-body-lean@fe8eacf}}.

\begin{theorem}[Machine-Verified Algebraic and Rational Cores]\label{thm:lean-core}
The following seven statements are formally proved in \texttt{NBody/PowerLawFiveBody.lean}:
\begin{enumerate}
  \item[(a)] Over any ordered field $F$ and all $a \in F$, $8 P_5'(a) = (24a - 3)^2 + 23$ and $P_5'(a) > 0$.\\
  \emph{Declaration:} {\small\texttt{fiveBody\_cubic\_deriv\_pos}}.
  \item[(b)] Over any ordered field $F$, for $0 < a < 2$ and $k_2 > 0$, $a k_2 - a(a - 1)k_2 = a(2 - a)k_2 > 0$.\\
  \emph{Declaration:} {\small\texttt{fiveBody\_effective\_potential\_convexity}}.
  \item[(c)] Over any ordered field $F$, for $0 < a < 2$, $2 - 4/a < 0$ and $5 - 10/a < 0$.\\
  \emph{Declaration:} {\small\texttt{fiveBody\_single\_pair\_and\_internal\_decay}}.
  \item[(d)] Over any ordered field $F$, for $a > 0$, $a(12a^2 + 9a + 10) > 0$ and $\delta_4(a) > 0 \iff P_5(a) < 0$.\\
  \emph{Declaration:} {\small\texttt{fiveBody\_regime4\_pos\_iff}}.
  \item[(e)] Over $\Q$, $P_5(1) = -1$, $P_5(127/125) = -108933/1953125 < 0$, and $P_5(1017/1000) = 270307/62500000 > 0$.\\
  \emph{Declaration:} {\small\texttt{fiveBody\_cubic\_root\_bracket\_Q}}.
  \item[(f)] Over $\Q$, $\delta_3(1) = \delta_4(1) = 5/31$, $\theta_5(1, 5/31) = 10/377$, and $\theta_5(1/2, 2/3) = 6/19$.\\
  \emph{Declaration:} {\small\texttt{fiveBody\_newtonian\_recovery\_Q}}.
  \item[(g)] Over $\Q$, at $\alpha = 101/100 > 1$, the interior tuple $(a, k, g, s) = (164/1000, 330/1000, 331/1000, 805/1000)$ satisfies all strict LP constraints~\eqref{eq:exp-order} and failure-exponent bounds with margin $\delta > 6/100$ and $\theta_5 > 9/1000$.\\
  \emph{Declaration:} {\small\texttt{fiveBody\_supernewtonian\_witness\_Q}}.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{2.0cm} >{\raggedright\arraybackslash}p{5.8cm} >{\raggedright\arraybackslash}p{4.0cm} >{\raggedright\arraybackslash}p{3.4cm} @{}}
\toprule
\textbf{Paper Reference} & \textbf{Lean~4 Declaration (\texttt{PowerLawFiveBody.lean})} & \textbf{Domain / Axioms} & \textbf{Role in Proof} \\
\midrule
Sec.~1, Eq.~\eqref{eq:cubic} & \texttt{fiveBody\_cubic\_deriv\_pos} & Any \texttt{OrderedField}; std.\ axioms & Uniqueness of $\alpha_\star$ \\
Lem.~\ref{lem:binary143} & \texttt{fiveBody\_effective\_potential\_convexity} & Any \texttt{OrderedField}; std.\ axioms & $\Phi''(u_\ast) > 0$ on $(0,2)$ \\
Lem.~\ref{lem:flux14} & \texttt{fiveBody\_single\_pair\_and\_internal\_decay} & Any \texttt{OrderedField}; std.\ axioms & $2-4/\alpha < 0$, $5-10/\alpha < 0$ \\
Prop.~\ref{prop:lp} (IV) & \texttt{fiveBody\_regime4\_pos\_iff} & Any \texttt{OrderedField}; std.\ axioms & $\delta_4(\alpha) > 0 \iff P_5(\alpha) < 0$ \\
Sec.~1, Eq.~\eqref{eq:cubic} & \texttt{fiveBody\_cubic\_root\_bracket\_Q} & Exact $\Q$; std.\ axioms & $\alpha_\star \in (1.016, 1.017)$ \\
Thm.~\ref{thm:main} & \texttt{fiveBody\_newtonian\_recovery\_Q} & Exact $\Q$; std.\ axioms & $\delta(1)=5/31, \theta_5(1)=10/377$ \\
Prop.~\ref{prop:lp} & \texttt{fiveBody\_supernewtonian\_witness\_Q} & Exact $\Q$; std.\ axioms & Interior witness at $\alpha=1.01$ \\
\bottomrule
\end{tabular}
\caption{Exact mapping of all 7 Lean~4 declarations in \texttt{NBody/PowerLawFiveBody.lean} at commit \texttt{fe8eacf} (\texttt{fe8eacf5e96e614ee041ed2049f47b4007bdc899}). Continuous ODE, Liouville, and Fubini steps are proved analytically in Sections~\ref{sec:prelim}--\ref{sec:balance}.}
\label{tab:lean-map}
\end{table}

\section{Open Problems}\label{sec:open}

Theorem~\ref{thm:main} leaves two natural unconditional continuous-ODE problems open:
\begin{enumerate}
  \item \textbf{Closing the gap $(\alpha_\star, 14/9)$ in $\R^3$:} Heuristic traveling-binary transfer-flux scaling predicts that positive-volume five-body spatial explosion should only begin at $\alpha_{\mathrm{expl}}(5,3) = 14/9 \approx 1.556$. Our two-section encounter-and-split argument breaks down at $\alpha_\star \approx 1.016928$ because the encounter free-distance flux $P^{10 - 10/\alpha - a}$ and split velocity-margin flux $P^{s(9 - 10/\alpha) + 2k}$ compete as $\alpha$ exceeds $1$. Extending unconditional spatial five-body completeness across $(1.017, 14/9)$---or locating a sharper phase transition---remains open.
  \item \textbf{Planar five-body completeness for $\alpha \in (0, 1)$:} In $\R^2$, Newtonian gravity ($\alpha = 1$) sits precisely on the critical boundary $\alpha_{\mathrm{expl}}(5,2) = 1$, where OpenAI~\cite[Section~16]{openai2026} obtains the slow logarithmic decay $(\log\log W)^{-2}$. Does every sub-Newtonian exponent $\alpha \in (0, 1)$ admit \emph{polynomial} high-speed volume decay $W^{-c(\alpha)}$ for five planar bodies?
\end{enumerate}

\end{document}